\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Sampling periodic ground states across sizes in a Gaussian spin glass},
pdfauthor={Yan Ru Pei},
pdfkeywords={Edwards-Anderson model, Gaussian spin glass, metastate, ground-state pairs, total variation, weighted empirical measures}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Sampling periodic ground states across sizes\\ in a Gaussian spin glass}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25768469}{\nolinkurl{https://doi.org/10.5281/zenodo.25768469}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle

\begin{abstract}
We use a single realization of the bonds in the zero-field Gaussian
Edwards--Anderson model in dimension \(d\ge 2\). On periodic cubes of side
\(2L+1\), we average over radii \(L\ge 3\) with weights \(1/(L\log L)\).
For any integer \(p>3d\), start at \(L\) and repeatedly raise the radius
to the power \(p\). At zero temperature, the weighted empirical law of the
ground-state pairs at the first \(m\) radii converges almost surely to the
law of \(m\) independent draws from the stationary pair distribution
conditional on the bonds, for every positive integer \(m\).
This gives a test for each finite lower bound on the size of its support.
At each fixed temperature the weighted spin measures converge almost surely
to the conditional law of one spin sample. The proof compares entire spin
patterns in growing windows given their internal bonds and then averages
martingale differences over blocks of radii.
\end{abstract}

\section{What can one realization tell us?}

In a finite periodic Gaussian spin glass, the ground state is almost surely
unique up to a global spin flip. As the box grows, the pair of configurations
can change. How much can we learn about the distribution of infinite-volume
pairs by varying only the size of the box? In three dimensions, for example,
we will use the two radii \(L\) and \(L^{10}\) in the same realization of
the bonds. With an explicit weighting of \(L\), the local frequencies for
these two boxes agree in the limit with those of two independent draws from
the conditional distribution of pairs.

The motivation is Physics Commons problem
\href{https://openrsi.foundation/openrsi-physics/\#commons/p/PC-008530}{PC-008530}
\cite{PC}, which asks how many ground-state pairs the periodic metastate
supports in three dimensions. We give a way to test for any prescribed
number of distinct pairs using unperturbed boxes.

\subsection*{Coupling the boxes}
Take independent standard normal bonds \(J_e\) on the nearest-neighbor edges
of \(\Z^d\), \(d\ge 2\). Write \(\mathbb P\) for their law and \(\mathbb E\)
for expectation over the disorder. Identify the torus of side \(2L+1\)
with \(\Lambda_L=[-L,L]^d\cap\Z^d\), for integers \(L\ge 1\). At each
\(x\in\Lambda_L\) assign the bond \(J_{\{x,x+e_i\}}\) to the edge in
positive coordinate direction \(i\), including when the endpoint wraps
around the torus. This convention couples all radii through the same \(J\)
as in \cite[\S3.3]{queries}.

For spins \(\sigma_x\in\{-1,1\}\), the periodic measure \(\mu_{L,J}\)
assigns weight proportional to
\[
 \exp\bigg\{\beta\sum_{x\in\Lambda_L}\sum_{i=1}^d
       J_{\{x,x+e_i\}}\sigma_x\sigma_{x+e_i}\bigg\},
\]
where we extend the spins periodically to \(\Z^d\).
At \(\beta=\infty\) use the uniform measure on the maximizers of the sum
in the exponent. Two configurations with the same edge products agree up
to reversal by connectivity. Distinct product vectors give different scores
almost surely by continuity of the disorder. Write \(X_L\) for the resulting
unordered pair, extended periodically.

Fix \(\beta\in[0,\infty]\). By Pei \cite[Theorem~1]{stationary} there is
a unique law \(\nu\) of \(J\) and one spin configuration with the following
properties. Its disorder marginal is \(\mathbb P\), it is invariant under
simultaneous translations, and the spins given the bonds obey the zero-field
Gibbs specification. At \(\beta=\infty\) the last condition means that no
finite spin change can increase the sum of bond times spin product over
edges meeting the changed set. The theorem applies since the Gaussian
density is even and log-concave. Write \(\mu_J\) for the conditional spin
law. It is spin-flip invariant and translation covariant almost surely.
At zero temperature write \(\kappa_J\) for its projection to unordered pairs.
Any translation-covariant kernel on ground-state pairs gives such a stationary
law by choosing the sign fairly. Thus uniqueness identifies the kernel,
leaving its support size to be determined.

\subsection*{Two limits}
Let \(\mathcal F_r\) be the field generated by bonds with both ends in
\(\Lambda_r\) and let \(Y_r=\sigma|_{\Lambda_r}\). Denote the joint law
\(\mathbb P(dJ)\mu_{L,J}(d\sigma)\) by \(P_L\).
Total variation is the supremum of the absolute probability difference
over events.

\begin{theorem}\label{tv}
For integers \(1\le r\le L/8\), uniformly in \(\beta\in[0,\infty]\),
\[
 \mathbb E\big\|P_L(Y_r\in\cdot\mid\mathcal F_r)
          -\nu(Y_r\in\cdot\mid\mathcal F_r)\big\|_{\mathrm{TV}}
 \le C_d\big(r^{3d}/L\big)^{1/4},
\]
where \(C_d\) depends only on the dimension.
\end{theorem}

The estimate permits conditioning on a growing region of disorder.
To pass to observations at a single fixed disorder, put
\[
 w_L=\frac{1}{L\log L}\quad(L\ge3),\qquad
 W_N=\sum_{L=3}^N w_L\sim\log\log N.
\]
Use the product topology on spin configurations and its quotient by
global spin flip on pairs. Arrows below denote weak convergence.

\begin{theorem}\label{emp}
At each fixed \(\beta\in[0,\infty]\), for almost every \(J\),
\[
 \frac{1}{W_N}\sum_{L=3}^N w_L\mu_{L,J}
       \ \Longrightarrow\ \mu_J.
\]
At zero temperature, almost surely for every integer \(p>3d\) and every
positive integer \(m\),
\[
 \frac{1}{W_N}\sum_{L=3}^N w_L
   \delta_{(X_L,X_{L^p},\ldots,X_{L^{p^{m-1}}})}
       \ \Longrightarrow\ \kappa_J^{\otimes m}.
\]
\end{theorem}

For \(m=1\) the tuple consists of \(X_L\) alone. At positive temperature
the first limit concerns the average of the spin measures. It determines
the barycenter and leaves the distribution of Gibbs measures around that
barycenter unspecified.

\subsection*{Relation to earlier results}
Aizenman and Wehr \cite[Proposition~5.1 and Appendix~I.b]{aw}
construct a distribution on Gibbs states by first fixing the disorder
in a window and averaging over the exterior. A different way to generate
a distribution is to keep the whole disorder fixed and vary the volume.
Newman \cite[Research Problem~4.10, pp.~58--59]{newman} asks for
almost-sure convergence of the ordinary empirical distribution of
finite-volume states over all sizes. The construction of Newman and Stein
in \cite[Theorem~4.11]{newman} selects both a further subsequence of
sizes and a subsequence of empirical sample counts to realize a conditional
limit. Read \cite[\S III.2, pp.~11--12 of the preprint]{read} discusses
how correlations across sizes can obstruct empirical convergence and
the role of widely separated sizes. Theorem~\ref{emp} uses every integer
base radius from \(3\) to \(N\) and every cutoff \(N\), with the weights
above. Its product limit describes the observations at the prescribed
radii within each tuple.

For the same Gaussian ground-state pairs, Pei
\cite[\S3.3, Theorem~9]{queries} proved convergence against every
\emph{fixed} disorder event \(A\). For a pair cylinder \(C\),
\[
 \mathbb E[\mathbf 1_A\mathbf 1_{\{X_L\in C\}}]
        \longrightarrow \mathbb E[\mathbf 1_A\kappa_J(C)].
\]
Along each prescribed deterministic subsequence, almost surely every
neighborhood of every support point is visited infinitely often.
More precisely, if \(F_N(C)\) is the ordinary fraction of visits to \(C\)
among the first \(N\) terms of that subsequence, then
\[
 \liminf_{N\to\infty} F_N(C)\le \kappa_J(C)
                   \le\limsup_{N\to\infty} F_N(C)
\]
almost surely \cite[\S3, Proposition~3]{chaos}. To obtain a limit for
the weighted frequencies, we need to allow the disorder event to vary
with \(L\). Theorem~\ref{tv} gives that control for the whole window.

Feng-Yuan Kuang's submission to Physics Commons
\cite[\S\S1--3]{kuang} obtains independent conditional samples in the
limit by perturbing the bonds independently on one torus in dimension
three. With Ornstein--Uhlenbeck times \(t_L\downarrow0\) satisfying
\(t_L\log\log L\to\infty\), the conditional probabilities of fixed
window patterns converge in mean square. Kuang uses distinct patterns
to test the size of the support. We use the same test in
Corollary~\ref{support} with samples supplied by the power sequence
in Theorem~\ref{emp}. All the observed pairs use the original bonds.

The proof has two steps. First, a one-bond comparison lets us smooth
arbitrary tests of the disorder at a cost uniform in temperature. This
extends a concentration estimate for Lipschitz tests to total variation.
Second, at radius \(L^p\) the conditioning window can contain every
bond used at radius \(L\). The weights let us group the errors into
blocks of bounded weight and apply a martingale strong law.

\section{Conditioning on a growing window}
\begin{proof}[Proof of Theorem~\ref{tv}]
The left side of the bound equals the total variation distance between
the joint laws of the internal disorder and \(Y_r\). Indeed the disorder
marginals agree. At each disorder vector, selecting the patterns with
positive conditional probability difference gives a measurable maximizing
event.

\paragraph{Comparison for Lipschitz tests.}
First let \(f\) be a test of these variables with \(|f|\le1\), Euclidean
Lipschitz constant \(D\) in the disorder at fixed spins, \(q\) bonds and
\(k\) spins including all their endpoints. We can take all internal bonds
and all window spins. Choose a cube \(B\) of side \(L\) whose sites and
exterior neighbors lie in the chosen representatives \(\Lambda_L\).
Let \(A\) average the translates of \(f\) over the \(N=(L-2r)^d\)
placements of the window inside \(B\).

For exterior neighbor spins \(\tau\), denote the pinned measure in \(B\)
by \(\mu_{B,J}^{\tau}\). Set \(c=\mathbb E\mu_{B,J}^{+}(A)\), using
all-plus pins. The Gaussian case of Pei
\cite[Theorem~2, equation~(3)]{stationary} gives, with this one
deterministic center for all pins and all \(u>0\),
\[
 \mathbb E\max_\tau\mu_{B,J}^{\tau}(|A-c|>u)
 \le 2^{2dL^{d-1}+1}\exp\{-Nu^2/(2M)\},
 \qquad M=qD^2+k^2 .
\]
The bonds meeting \(B\), including those crossing its boundary, are
distinct independent Gaussians in both systems. Conditioning on the
disorder and exterior spins gives the pinned law in each. At zero
temperature the pinned optimizer is unique almost surely for every
choice of pins simultaneously. Distinct interior configurations differ
on some edge product by connectivity to the pins, so each tie lies on
a proper hyperplane. Taking the maximum allows the actual pins to depend
on the disorder.

Under \(\nu\) stationarity gives \(\nu A=\nu f\). Under \(P_L\) the
assigned torus bonds and spins are jointly invariant under torus shifts.
All placements use only these variables, so \(P_L A=P_L f\). This
argument requires no translation invariance of the infinite disorder
coupled to the periodically extended spins.

Put \(B_0=(2dL^{d-1}+1)\log 2\) and \(t=\sqrt{2MB_0/N}\).
Integrating the tail bound capped at one gives at most \(t+M/(Nt)\)
for each mean absolute deviation from \(c\), by bounding the Gaussian
tail above \(t\) using \(u/t\ge1\). Since \(N\ge(3L/4)^d\) and
\(q,k\le C_dr^d\), we obtain
\begin{equation}\label{lip}
 |P_L f-\nu f|\le C_d(r^{d/2}D+r^d)L^{-1/2}.
\end{equation}
In particular the joint laws on every fixed window converge weakly,
since bounded Lipschitz tests determine weak convergence.

\paragraph{Cost of smoothing the disorder.}
Now take any measurable \(f\) with \(|f|\le1\).
For \(0<\delta\le1\) replace the internal disorder vector \(z\) by
\[
 z'=\rho z+\delta G,\qquad \rho=\sqrt{1-\delta^2},
\]
where \(G\) is an independent standard Gaussian vector. Write
\(f_\delta(z,y)=\mathbb E_G f(z',y)\). Translating the Gaussian density
in a unit direction gives a Lipschitz constant at most
\(\rho\mathbb E|G_1|/\delta\), independently of the dimension of \(z\).

On any torus containing the window without identifications,
\begin{equation}\label{smooth}
 |P_L f_\delta-P_L f|\le Cq\delta.
\end{equation}
Indeed, let \(J'\) use \(z'\) in place of \(z\) and leave all other
bonds unchanged. Compare the spin measures at \(J\) and \(J'\), testing
both with \(f(z',\cdot)\). Their expected values are \(P_L f_\delta\)
and \(P_L f\), respectively, since \(J'\) has the same law as \(J\).
Replace the \(q\) bonds one at a time and telescope.

With all other current bonds fixed, the spin law is a mixture of the
two laws restricted to the two possible products across the affected
edge. Each restricted law is independent of the value of this bond, since
its contribution is constant within the class. At zero temperature use
the uniform maximizing law within each class, even for a class of zero
weight. The weight \(h(v)\) of the positive class is nondecreasing in
the bond value \(v\), by comparing the two exponential weights or the
two optimal scores. The zero-temperature case is the single-bond
transition of Newman and Stein \cite[\S5, equation~(14) and
Proposition~4 of the preprint]{ns}.

The old and new values \(U,V\) are standard normals of correlation
\(\rho\), independent of the other current bonds. The total variation
cost is at most \(|h(U)-h(V)|\). Integrating over levels of \(h\) bounds
its conditional expectation by the largest probability that \(U,V\)
straddle a fixed threshold. The midpoint \((U+V)/2\) is independent of
\(U-V\) and has variance \((1+\rho)/2\ge1/2\). Given the difference,
the midpoint must lie in an interval of length \(|U-V|\) to straddle
the threshold. The density of the midpoint is bounded and
\(\mathbb E|U-V|\le\sqrt{2(1-\rho)}\le\sqrt2\,\delta\).
Summing over the bonds and allowing a factor two for signed tests
proves \eqref{smooth}.

\paragraph{Passage to the stationary law.}
Fix \(r,\delta\) and send an auxiliary torus radius to infinity.
Both the original and smoothed joint window laws converge weakly to
their counterparts under \(\nu\) by \eqref{lip}, since the smoothing
kernel preserves bounded continuous tests. Total variation is lower
semicontinuous under joint weak convergence of the two measures by its
bounded continuous test characterization. The uniform bound
\eqref{smooth} therefore holds also for \(\nu\).

Applying \eqref{lip} to \(f_\delta\) and using the two smoothing
bounds gives
\[
 |P_L f-\nu f|\le C_d\left(r^d\delta+
       \frac{r^{d/2}}{\delta\sqrt L}+\frac{r^d}{\sqrt L}\right).
\]
Take \(\delta=(Lr^d)^{-1/4}\). The first two terms equal
\((r^{3d}/L)^{1/4}\) and the last is no larger when \(r^{3d}\le L\).
Otherwise the trivial total variation bound suffices.
\end{proof}

\section{Frequencies along a single realization}
\begin{proof}[Proof of Theorem~\ref{emp}]
Choose an integer \(p>3d\) and fix
\[
 \frac1p<a<\frac1{3d},\qquad r(n)=\lfloor n^a\rfloor.
\]
For a local spin cylinder indicator \(h\) put
\(f_n=\mu_{n,J}(h)\) and \(g=\mu_J(h)\). For large \(n\), the
conditioning window contains the support of the test and \(r(n)\le n/8\).
Theorem~\ref{tv} gives
\[
 \mathbb E\big|\mathbb E[f_n\mid\mathcal F_{r(n)}]
              -\mathbb E[g\mid\mathcal F_{r(n)}]\big|
 \le C_d n^{-(1-3da)/4}.
\]
Set \(n=L^b\) for any fixed positive integer \(b\). The right side
is summable against \(w_L\), so by Tonelli the weighted sum of absolute
differences on the left, before expectation, is finite almost surely.
Also \(\mathbb E[g\mid\mathcal F_{r(n)}]\to g\) almost surely by
martingale convergence, since these fields exhaust the disorder.
As \(W_N\to\infty\), it follows that almost surely
\begin{equation}\label{replace}
 \frac1{W_N}\sum_{L=3}^N w_L
       \big|\mathbb E[f_n\mid\mathcal F_{r(n)}]-g\big|\longrightarrow0 .
\end{equation}

\paragraph{Averaging the centered terms.}
Let \(H_L\) be any fixed sequence of \(\mathcal F_{r(n)}\)-measurable
factors bounded by one in absolute value. Define
\[
 Z_L=H_L\big(f_n-\mathbb E[f_n\mid\mathcal F_{r(n)}]\big),
 \qquad n=L^b .
\]
Then \(\mathbb E[Z_L\mid\mathcal F_{r(n)}]=0\) and \(Z_L\) is
\(\mathcal F_{n+1}\)-measurable by the choice of wrap bonds.

Group radii into blocks \(I_j=\{L:\exp(2^j)\le L<\exp(2^{j+1})\}\)
for \(j\ge0\). Each block has bounded total weight by integral
comparison, since the integral of \(1/(x\log x)\) between the two
endpoints is \(\log 2\). Choose an integer \(s\) with \(a2^{s-1}>1\).
Consider one residue class of \(j\) modulo \(s\). Use the filtration
\(\mathcal F_{R_j}\) at radii \(R_j=\max_{L\in I_j}(L^b+1)\).
For all sufficiently large \(j\),
\[
 R_j\le\exp(b2^{j+1})+1
       <\exp(ab2^{j+s})-1
       \le\min_{L\in I_{j+s}}r(L^b).
\]
Thus the tower property makes \(\sum_{L\in I_j} w_L Z_L\) bounded
martingale differences along the class after finitely many initial
blocks. Their sums divided by the number of blocks tend almost surely
to zero. Indeed, dividing the successive differences by their indices
gives a martingale series with summable second moments of the increments,
so the series converges almost surely and Kronecker's lemma applies.
There are \(O(W_N)\) blocks through \(N\), and the last incomplete
block has bounded weight. Summing over the \(s\) classes proves
\[
 \frac1{W_N}\sum_{L=3}^N w_L Z_L\longrightarrow0
 \quad\text{almost surely}.
\]
Together with \eqref{replace} this allows us to replace \(f_n\) by
\(g\) in the weighted average against \(H_L\), with error tending to
zero almost surely.

\paragraph{Successive powers.}
Take \(H_L=1\), \(b=1\) for the first assertion on cylinder tests.
At zero temperature, each flip-invariant cylinder on spins defines a
pair event, and its finite-volume expectation is exactly the indicator
of that event for \(X_n\). Apply the replacement to the last factor
of a product of \(m\) such indicators, possibly for different cylinders,
at the radii in the theorem. For \(m\ge2\), set \(b=p^{m-1}\) and let
\(H_L\) be the product of the earlier factors. They use only bonds
internal to radius \(n^{1/p}+1\), which is at most \(r(n)\) eventually
since \(ap>1\). We may discard the finitely many exceptions.
The replacement leaves \(g\) for the last test as a multiplier independent
of \(L\), so it factors out of the shorter average. Induction now gives
the product of the \(m\) conditional probabilities.

The cylinder tests form a countable determining family on the compact
spin space, as do flip-invariant cylinders on the quotient and their
products on finite powers. Taking a countable intersection over the tests
and the integers \(p,m\) proves the asserted limits at each fixed
temperature.
\end{proof}

\section{Counting distinct pairs}
For an edge \(e=xy\) let \(D_e(X)=\sigma_x\sigma_y\) for either
representative of \(X\) and set \(u_e(J)=\kappa_J(D_e=1)\).
An unordered pattern on \(\Lambda_r\) is the restriction of a pair
to that box, modulo global flip. Connectivity makes this equivalent to
listing all internal edge products.

\begin{corollary}\label{support}
At zero temperature and for integer \(p>3d\), the weighted disagreement
frequency for any fixed edge \(e\) satisfies almost surely
\[
 \frac1{W_N}\sum_{L=3}^N w_L
     \mathbf 1_{\{D_e(X_L)\ne D_e(X_{L^p})\}}
 \longrightarrow 2u_e(J)(1-u_e(J)).
\]
The kernel \(\kappa_J\) is a point mass almost surely if and only if
the expected limiting frequency is zero for one specified edge.

For a positive integer \(m\), let \(A_{L,r,m}\) be the event that the
\(m\) pairs at the radii of Theorem~\ref{emp} have \(m\) distinct
unordered patterns on \(\Lambda_r\). Almost surely,
\[
 \lim_{r\to\infty}\lim_{N\to\infty}
      \frac1{W_N}\sum_{L=3}^N w_L\mathbf 1_{A_{L,r,m}}>0
 \quad\Longleftrightarrow\quad
 |\operatorname{supp}\kappa_J|\ge m .
\]
\end{corollary}

\begin{proof}
The disagreement formula follows from Theorem~\ref{emp} with two
coordinates. Its right side equals half the conditional variance of
\(D_e\) under \(\kappa_J\), linking the frequency to the variance test
of \cite[Proposition~8]{queries}. By uniqueness of the stationary law,
lattice rotations preserve it, as do translations. Thus the expected
limits agree across all edges. A zero expectation for one forces every
edge product to be fixed conditionally, simultaneously almost surely
by countability. The products determine the pair by connectivity.
Conversely a point mass gives zero disagreement. The event that the
kernel is a point mass is translation invariant modulo null sets and
hence has probability zero or one by ergodicity of the disorder.

For each fixed \(r\), Theorem~\ref{emp} gives the probability of distinct
patterns under \(\kappa_J^{\otimes m}\) as the inner limit. As in
Kuang's counting argument \cite[\S3]{kuang}, these events increase
to the event of distinct full pairs, since finitely many distinct pairs
can be distinguished in one sufficiently large window. If the support
has at least \(m\) points, choose disjoint cylinder neighborhoods of
\(m\) such points. Each has positive mass, so independent draws can
hit them in order with positive probability. If the support has fewer
than \(m\) points, distinctness has probability zero.
\end{proof}

For instance, in dimension three the test with \(p=10\) uses \(L\)
and \(L^{10}\) for two pairs, and adds \(L^{100}\) for three.
The argument leaves open the actual support size in PC-008530.
It also leaves open almost-sure convergence of the ordinary unweighted
empirical distribution over all sizes.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}